\documentclass[11pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{graphicx}
\usepackage{placeins}
\usepackage[letterpaper,textwidth=394pt,textheight=604pt,centering,headheight=14pt,headsep=16pt]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{bookmarksopen=true,bookmarksopenlevel=0,pdftitle={Sampling Bases by Absolute Determinant and Estimating Zonotope Volume},pdfauthor={Adam Guetz}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb R}
\newcommand{\ESS}{\rho}

\DeclareMathOperator{\spn}{span}
\DeclareMathOperator{\Pf}{Pf}

\title[Sampling bases and estimating zonotope volume]{Sampling Bases by Absolute Determinant and Estimating Zonotope Volume}
\author{Adam Guetz}
\address{Learned Response Labs}
\email{learnedresponselabs@gmail.com}
\thanks{ORCID \href{https://orcid.org/0000-0003-0105-4628}{0000-0003-0105-4628}. See
\hyperref[process]{A note on process} for authorship and review status.
This is the second version. The first is \href{https://doi.org/10.5281/zenodo.25182614}{doi:10.5281/zenodo.25182614}.}
\date{December 22, 2026}

\begin{document}

\begin{abstract}
For a real $k\times n$ matrix of rank $k$, the volume $Z$ of the zonotope generated by its
columns is the sum of their absolute maximal minors. An in-order walk decides which columns
to take using a nested Cauchy--Schwarz bound $u$. In exact arithmetic, rejection gives samples
proportional to the absolute minors with acceptance probability $Z/u(\mathrm{root})$.
A second walk gives an unbiased importance estimate of $Z$ with relative effective sample
size at least this ratio. For exact $\ell_1$ Lewis weights the ratio is at least
$\sqrt{k!/k^k}$ after deleting zero columns.

Rank constraints on disjoint or nested sets of columns can remove an exponential loss in
acceptance. On a simple connected family in dimension $2m$, the restricted walk with unit
weights accepts with probability above $0.9428$, while the best unrestricted weighting
gives order $m^{3/4}(2/3)^m$. On three random graph matrices
of size $100\times200$, where direct exact samplers are known, matching lower bounds and a search over trees of column sets raise acceptance
by factors of $174$ to $183$. An example shows that improving acceptance can lower
importance efficiency.

For the unrestricted sampler, floating-point measurements on random zonotopes up to
dimension 100 give relative effective sample sizes of $0.87$ to $0.97$. For free-fermion
intervals of length 100, changing the column order raises the measured efficiency by up to
a factor of about three when estimating the index-$1/2$ stabilizer R\'enyi entropy.
These measurements are specific to the tested instances. Floating-point rounding can violate the exact weight bound.

This second version adds the results on rank constraints (Section~\ref{sec:caps} and Appendix~\ref{app:caps}) and their code.
The theorems and measurements of the first version are unchanged.
\end{abstract}

\maketitle

\section{Introduction}

Let $A$ be a real $k\times n$ matrix of rank $k$ with columns $a_1,\dots,a_n$. For a $k$-subset $B\subseteq[n]$
write $d_B=|\det A_B|$. The zonotope $\sum_i[0,a_i]$ has volume
\[
  Z(A)=\sum_{|B|=k} d_B
\]
\cite{Shephard1974}, and computing $Z(A)$ exactly is \#P-hard \cite{DyerGritzmannHufnagel1998}, \cite[\S36.3]{GritzmannKlee2017}.
The same sum appears outside geometry. For a real fermionic Gaussian state, the stabilizer R\'enyi entropy of
index $1/2$ is governed by the sum of the absolute values of all minors of a correlation matrix
\cite{KhassehRamirezTrinoRajabpour2026}, and that sum is $Z([I\mid G])$ (Lemma~\ref{lem:minors}).

This note samples bases without a Markov chain. The columns are decided in order, and each decision is split in
proportion to an upper bound $u$ on the sum of $d_B$ over the completions below each branch. The bound at a node is
the geometric mean of an elementary symmetric polynomial of column weights and a projected Gram determinant, and both
have closed forms (Lemma~\ref{lem:closed}). By Cauchy--Schwarz the bound is nested: the two branches' bounds add up to
at most the node's, and at a leaf the bound is $d_B$ (Lemma~\ref{lem:nest}). Two samplers follow in the standard way.
Walking with probabilities $u(\text{child})/u(\text{node})$ and stopping with the remainder is acceptance--rejection,
the self-reducible scheme of Huber and Law \cite{HuberLaw2008}: an accepted walk returns $B$ with probability
$d_B/Z$, the target distribution $\pi$. Splitting in proportion to the children's bounds, without stopping, is
sequential importance sampling, the design Harviainen and Koivisto use for permanents, with the bounds of Huber and
Law \cite{HarviainenKoivisto2024}: it reaches $B$ with probability $q(B)$, and the weight $W=d_B/q(B)$ is an unbiased
estimator of $Z$. The main guarantee is then the following. Let $A$ have no zero column (a zero column lies in no basis and can be
deleted first), and let $\ESS_q=Z^2/\mathbb E_q[W^2]$ be the relative effective sample size of the importance
sampler. In exact arithmetic, with the exact $\ell_1$ Lewis weights of $A$,
\[
  \ESS_q=\frac{Z^2}{\mathbb E_q[W^2]}\ \ge\ \Pr(\text{accept})=\frac{Z}{u(\text{root})}\ \ge\ \sqrt{\frac{k!}{k^k}}
\]
(Propositions~\ref{prop:is}(c) and~\ref{prop:exact}, Theorem~\ref{thm:lewis}). The first inequality and the acceptance identity hold for any positive weights. The last bound is stated here for Lewis weights. The guarantee does not depend on $n$ or on the lengths of
the columns, but it decays exponentially in $k$: $\sqrt{k!/k^k}\approx e^{-k/2}(2\pi k)^{1/4}$. Since $u(\text{root})$
is computable exactly, the quality of either sampler is bounded in advance, and the ratio $Z/u(\text{root})$ is
estimated by the same run.

The target is the normalised geometric mean of two measures on $k$-sets whose conditional probabilities are available
in closed form, each step takes the normalised geometric mean of their two conditional laws, and $Z/u(\text{root})$ is
their Bhattacharyya affinity (Remark~\ref{rem:hellinger}). The acceptance rate is the mean over paths of a product of
local affinities, while the effective sample size depends on how that product varies, so the two can differ by a
factor exponential in $k$ (Example~\ref{ex:pairs}). The column order is one source of that difference: permuting the
columns together with their weights leaves $Z$ and $u(\text{root})$, and so the acceptance rate, unchanged, but it
can change both $q$ and the effective sample size considerably (Example~\ref{ex:pairs} and
Table~\ref{tab:order}).

There are two ways to improve the acceptance bound. The first changes the weights.
Weights that minimise $u(\text{root})$, when they exist, do at least as well as the Lewis weights; they solve a convex
program whose optimality condition equates the column marginals of the two measures (Remark~\ref{rem:optimal}). The
lower half of the bracket behind Theorem~\ref{thm:lewis}, $\sqrt{\det M}\le Z$, is the discrete case of Ball's lemma
that a zonoid in isotropic position has volume at least that of a cube \cite[Lemma~4]{Ball1991},
\cite[Theorem~2]{LutwakYangZhang2004}. The upper half is Cauchy--Schwarz followed by Maclaurin's inequality. With
uniform weights the root inequality $Z\le u(\text{root})$ is the bound $\sqrt{\binom nk}$ of Chakerian and Filliman for
the projections of a cube \cite{ChakerianFilliman1986}, and Hales and Song use a version weighted by spanning trees in
the proof of \cite[Theorem~2.2]{HalesSong2026}. We did not find the nested form of the inequality, or its use for
sampling, in the literature.

The second changes which sets we count. In the original bound a dependent completion
can increase the elementary symmetric sum without contributing any determinant.
Section~\ref{sec:caps} removes such terms by a fixed list of rank constraints, leaving the Gram
determinant alone. For disjoint or nested constraint sets the replacement sum has a simple
tree computation. On a family with no parallel columns and no direct-sum decomposition,
even the best choice of positive weights in the original bound loses exponentially to this
restriction (Theorem~\ref{thm:planes}). The conclusion concerns acceptance. The same change
can reduce the relative effective sample size of the other walk (Example~\ref{ex:cap-ess}).

Two other routes to approximating $Z$ are known. Volume algorithms for convex bodies apply, with polynomial-time
guarantees \cite{DyerFriezeKannan1991} and practical implementations for zonotopes by multiphase Monte Carlo with
cooling convex bodies \cite{ChalkisEmirisFisikopoulos,ChalkisFisikopoulos2021}. Alternatively, the measure
$\pi(B)\propto d_B$ can be sampled by Markov chains. The polynomial $\sum_B d_B\prod_{i\in B}x_i$ is the volume
polynomial of a zonotope and so is Lorentzian \cite[Theorem~4.1]{BrandenHuh2020}; Anari, Liu, Oveis Gharan and
Vinzant \cite[Theorem~1.7 and Corollary~1.8]{AnariLiuOveisGharanVinzant2019} give a polynomial-time approximate
sampler for measures $\det(L_S)^\alpha$ with $0\le\alpha\le 1$, which with $L=A^\top A$ and $\alpha=1/2$ is $\pi$, and
self-reducibility \cite{JerrumValiantVazirani1986} then gives a fully polynomial randomized approximation scheme for
$Z$. A third classical route samples $\pi$ from a uniform point of the zonotope \cite{GautierBardenetValko2017}, which
needs a uniform point first.

The universal guarantee decays exponentially in $k$. The Markov-chain route provides a
polynomial-time guarantee for approximate sampling on general inputs. In exact arithmetic the in-order sampler
offers exact samples and unbiased estimates without a mixing time, with an effective sample size bounded below in
advance. The released code works in floating point, where these guarantees are not certified and can fail badly on
inputs with catastrophic cancellation (Section~\ref{sec:numerics}); the gains reported below are measurements with
that code on the instances tested, not consequences of the bound. On random
zonotopes from the benchmark families of \cite{ChalkisEmirisFisikopoulos}, up to dimension 100, the measured relative
effective sample size with Lewis weights is 0.87 to 0.97, and plug-in estimates of the floor $Z/u(\text{root})$, with
$Z$ estimated, are 0.016 to 0.54 (Section~\ref{sec:experiments}). Reduced incidence matrices of graphs, whose nonzero maximal minors all have absolute value one, are a weak case,
although equal minors alone do not make one (Example~\ref{ex:pairs}). A defensive mixture with the $|\det|^2$ measure repairs it
(Section~\ref{sec:mixture}).

\section{The nested bound}\label{sec:bound}

Fix weights $w\in\R_{>0}^n$, write $w_T=\prod_{i\in T}w_i$ with $w_\emptyset=1$, $W=\operatorname{diag}(w)$, and let
$e_r$ denote the elementary symmetric polynomial of degree $r$, with $e_0=1$.

The columns are decided in the order $1,\dots,n$. A \emph{node} is a pair $(j,S)$ with $1\le j\le n+1$ and
$S\subseteq\{1,\dots,j-1\}$, $|S|\le k$: columns before $j$ are decided, $S$ is the set taken, and $m=k-|S|$ columns
remain to be taken from $\{j,\dots,n\}$. Its \emph{completions} are the $m$-subsets $T\subseteq\{j,\dots,n\}$. A node
with $m\ge1$ and $j\le n$ has two children, $(j+1,S\cup\{j\})$ (``in'') and $(j+1,S)$ (``out''). A node with $m=0$ is
a leaf, identified with the $k$-set $S$. Put
\[
  E(j,S)=\sum_T w_T=e_m(w_j,\dots,w_n),\qquad D(j,S)=\sum_T \frac{d_{S\cup T}^2}{w_T},
\]
the sums over the completions $T$, and $u(j,S)=\sqrt{E(j,S)\,D(j,S)}$. At a leaf $E=1$ and $D=d_S^2$, so $u=d_S$. An
empty sum is $0$ and the determinant of an empty matrix is $1$. So a node with fewer than $m$ columns left, in particular one with $j=n+1$ and
$m\ge1$, has $E=D=u=0$; and if $D(j,S)>0$, then at least $m$ columns are left and $E(j,S)>0$. At the root, by Cauchy--Binet,
\begin{equation}\label{eq:root}
  u(\text{root})^2=e_k(w)\sum_B\frac{d_B^2}{w_B}=e_k(w)\,\det(AW^{-1}A^\top).
\end{equation}

\begin{lemma}[Closed forms]\label{lem:closed}
Let $(j,S)$ be a node with $m\ge1$ and $j\le n$, and put $G_j=\sum_{i\ge j}a_ia_i^\top/w_i$. If the columns of $A_S$
are dependent, then $D(j,S)=0$. Otherwise let $Q\in\R^{k\times m}$ have orthonormal columns spanning
$\spn(A_S)^\perp$, and $c_i=Q^\top a_i$. Then:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $D(j,S)=\det(A_S^\top A_S)\,\det(Q^\top G_jQ)$; if $D(j,S)>0$, then $Q^\top G_jQ$ is positive definite.
\item If $D(j,S)>0$, then $u(\text{in})^2=p\,\tau\,u(j,S)^2$ and $u(\text{out})^2=(1-p)(1-\tau)\,u(j,S)^2$, where
\begin{align*}
  p&=\frac{w_j\,e_{m-1}(w_{j+1},\dots,w_n)}{e_m(w_j,\dots,w_n)}, &
  1-p&=\frac{e_m(w_{j+1},\dots,w_n)}{e_m(w_j,\dots,w_n)},\\
  \tau&=\frac{c_j^\top(Q^\top G_jQ)^{-1}c_j}{w_j}, &
  1-\tau&=\frac{\det(Q^\top G_{j+1}Q)}{\det(Q^\top G_jQ)}.
\end{align*}
\item If $c_j\ne0$ and $P\in\R^{m\times(m-1)}$ has orthonormal columns spanning $c_j^\perp$, the columns of $QP$ are an
orthonormal basis of $\spn(A_{S\cup\{j\}})^\perp$. If $c_j=0$, the columns of $A_{S\cup\{j\}}$ are dependent and the
in-child has $D=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
If $A_S$ has dependent columns, every $d_{S\cup T}$ vanishes. Otherwise, for an $m$-subset $T$ the Gram determinant of
$[A_S,A_T]$ factors through the Schur complement as $\det(A_S^\top A_S)\det(A_T^\top\Pi A_T)$, where $\Pi=QQ^\top$ is
the orthogonal projection onto $\spn(A_S)^\perp$, and $\det(A_T^\top\Pi A_T)=\det(Q^\top A_T)^2$ because $Q^\top A_T$
is square. Hence $D=\det(A_S^\top A_S)\sum_T\det(\hat C_T)^2$, where $\hat C$ has columns $\hat c_i=c_i/\sqrt{w_i}$ for
$i\ge j$, and by Cauchy--Binet $\sum_T\det(\hat C_T)^2=\det(\hat C\hat C^\top)=\det(Q^\top G_jQ)$, the determinant of a positive semidefinite matrix. This is (a).

Split $E=E_{\text{in}}+E_{\text{out}}$ and $D=D_{\text{in}}+D_{\text{out}}$ according to whether $j\in T$. The
completions without $j$ give, by the same argument, $D_{\text{out}}=\det(A_S^\top A_S)\det(Q^\top G_{j+1}Q)$, and
$Q^\top G_{j+1}Q=Q^\top G_jQ-\hat c_j\hat c_j^\top$, so the matrix determinant lemma gives
$D_{\text{out}}/D=1-\hat c_j^\top(Q^\top G_jQ)^{-1}\hat c_j=1-\tau$. For $E$, $e_m(w_j,\dots)=w_je_{m-1}(w_{j+1},\dots)
+e_m(w_{j+1},\dots)$, which gives $p=E_{\text{in}}/E$. The out-child has exactly $E_{\text{out}}$ and
$D_{\text{out}}$. The in-child has $E=e_{m-1}(w_{j+1},\dots)=E_{\text{in}}/w_j$ and
$D=\sum_{T'}d^2_{S\cup\{j\}\cup T'}/w_{T'}=w_jD_{\text{in}}$, because $w_{\{j\}\cup T'}=w_jw_{T'}$; its $u^2$ is
therefore $E_{\text{in}}D_{\text{in}}$. This is (b). For (c), $\spn(A_S,a_j)^\perp$ consists of the vectors $Qx$
with $x\perp c_j$.
\end{proof}

\begin{lemma}[Nesting]\label{lem:nest}
For every node with $m\ge1$ and $j\le n$, $u(\text{in})+u(\text{out})\le u(j,S)$. Consequently the sum of $d_B$ over
the leaves below a node is at most $u$ of that node, and in particular $Z\le u(\text{root})$.
\end{lemma}

\begin{proof}
If $D(j,S)=0$, both children have $D=0$, since their completions are completions of $(j,S)$. Otherwise
Lemma~\ref{lem:closed}(b) gives $u(\text{in})+u(\text{out})=u\,(\sqrt{p\tau}+\sqrt{(1-p)(1-\tau)})\le u$, by
Cauchy--Schwarz in $\R^2$. The second statement follows by induction from the leaves, where $u=d_B$, and from the nodes with $j=n+1$ and $m\ge1$, which have no completions and $u=0$.
\end{proof}

In floating point the computed values of $p$, $1-p$, $\tau$ and $1-\tau$ need not be exactly complementary, and the
product of computed step amplitudes need not equal $d_B/u(\text{root})$ (Section~\ref{sec:numerics}).

\section{Two samplers}\label{sec:samplers}

For a draw $W$ from a proposal $q$ with $\mathbb E_q W=Z$, the \emph{relative effective sample size} is
$\ESS_q=Z^2/\mathbb E_q[W^2]$. The mean $\hat Z_N$ of $N$ independent weights has relative variance
$\operatorname{Var}(\hat Z_N)/Z^2=(1/\ESS_q-1)/N$.

\begin{proposition}[Importance sampling]\label{prop:is}
Start at the root. At a node with $m\ge1$ and $u>0$, move to a child $c$ with probability
$u(c)/(u(\text{in})+u(\text{out}))$; stop at a leaf. Let $q(B)$ be the probability of reaching the leaf $B$, and
$W=d_B/q(B)$. Then
\begin{enumerate}[label=\textup{(\alph*)}]
\item $q(B)>0$ if and only if $d_B>0$;
\item $\mathbb E_q W=Z$, and $W\le u(\text{root})$ whenever $q(B)>0$;
\item $\ESS_q\ge Z/u(\text{root})$, so $\operatorname{Var}(\hat Z_N)/Z^2\le(u(\text{root})/Z-1)/N$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) If $d_B>0$, every node on the path to $B$ has $u\ge d_B>0$ by Lemma~\ref{lem:nest}, so every step toward $B$ has
positive probability. Conversely, the last step into $B$ has probability proportional to $u(B)=d_B$. (b)
Unbiasedness follows from (a). Along the path, with $c_t$ the child taken at step $t$ and $c'_t$ its sibling,
\[
  q(B)=\prod_t\frac{u(c_t)}{u(c_t)+u(c'_t)}\ \ge\ \prod_t\frac{u(c_t)}{u(\text{parent}_t)}=\frac{d_B}{u(\text{root})}.
\]
(c) $\mathbb E_q[W^2]=\sum_{d_B>0}d_B^2/q(B)\le u(\text{root})\sum_Bd_B=u(\text{root})\,Z$, the sum over the
positive minors by (a).
\end{proof}

\begin{proposition}[Exact sampling]\label{prop:exact}
Start at the root. At a node with $m\ge1$, move to the in-child with probability $u(\text{in})/u(\text{node})$, to the
out-child with probability $u(\text{out})/u(\text{node})$, and stop without output with the remaining probability.
Then the leaf $B$ is reached with probability $d_B/u(\text{root})$. Consequently a walk is accepted with probability
$Z/u(\text{root})$, an accepted walk returns $B$ with probability $d_B/Z$, and $u(\text{root})$ times the indicator of
acceptance is an unbiased estimator of $Z$ with relative variance $u(\text{root})/Z-1$.
\end{proposition}

\begin{proof}
The product $\prod_tu(c_t)/u(\text{parent}_t)$ telescopes to $u(B)/u(\text{root})=d_B/u(\text{root})$.
\end{proof}

\begin{remark}[Two endpoint measures]\label{rem:hellinger}
Consider two probability measures on $k$-sets,
\[
 P_0(B)=\frac{w_B}{e_k(w)},\qquad
 P_2(B)=\frac{d_B^2}{w_B\det(AW^{-1}A^\top)}.
\]
By \eqref{eq:root}, $\sqrt{P_0(B)P_2(B)}=d_B/u(\text{root})$. Thus $d_B/Z$ is their normalised
geometric mean and $Z/u(\text{root})=\sum_B\sqrt{P_0(B)P_2(B)}$ is their Bhattacharyya affinity. At a nonleaf node with $D>0$, the
quantities $p$ and $\tau$ of Lemma~\ref{lem:closed}(b) are the probabilities that $P_0$ and $P_2$ take column $j$,
conditional on the decisions above the node, and a step of Proposition~\ref{prop:is} takes the normalised geometric
mean of these two Bernoulli laws. Its normaliser $a=\sqrt{p\tau}+\sqrt{(1-p)(1-\tau)}\le1$ is their affinity, and
$u(\text{in})+u(\text{out})=a\,u(\text{node})$. Keeping the local normalisers in the proof of Proposition~\ref{prop:is}(b)
gives the following identity along the path to $B$,
\[
  W=u(\text{root})\prod_ta_t=u(\text{root})\,e^{-L},\qquad L=-\sum_t\log a_t\ \ge\ 0,
\]
so $Z/u(\text{root})=\mathbb E_q[e^{-L}]$ and $\ESS_q=\mathbb E_q[e^{-L}]^2/\mathbb E_q[e^{-2L}]$. The acceptance rate
of Proposition~\ref{prop:exact} is the mean of $e^{-L}$ over paths; the effective sample size depends only on how
$e^{-L}$ varies across them. If $L$ takes the same value on every path, the importance sampler is exact however small
the acceptance rate. The bound and both samplers work for any order of the columns, and the order enters only through
$q$: a joint permutation of the columns and their weights leaves $Z$ and $u(\text{root})$, and so the acceptance rate and
the floor $Z/u(\text{root})$, unchanged, while the law of $L$ under $q$, and with it $\ESS_q$, can change. Example~\ref{ex:pairs}
shows this on a small family, and Table~\ref{tab:order} on the free-fermion matrices of Section~\ref{sec:physics}.
\end{remark}

\begin{example}[Paired columns]\label{ex:pairs}
Let $A=[e_1,e_1,e_2,e_2,\dots,e_k,e_k]$, in this order, with equal weights. These are its Lewis weights (each $1/2$),
and $u(\text{root})$ is unchanged when all weights are scaled together. The bases take one column from each pair, so
$Z=2^k$, and $u(\text{root})^2=\binom{2k}k2^k$ by \eqref{eq:root}. On every path the sampler can take, before the pair of $e_c$ each
earlier pair has given one column, so $m=k-c+1$ columns remain to be taken from $2m$. At the first column of the pair $p=\tau=1/2$, so
$a=1$ and each child has probability $1/2$. If a take at $m=1$ ends the walk, the unused second column contributes no factor (equivalently $a=1$).
Whenever the second column is visited, one child has $D=0$: after a take $\tau=0$ and
$p=(m-1)/(2m-1)$, after a skip $\tau=1$ and $p=m/(2m-1)$, and either way $a=\sqrt{m/(2m-1)}$. Hence $q$ is uniform on
the $2^k$ bases, $W$ is constant and $\ESS_q=1$, while
\[
  \frac Z{u(\text{root})}=\prod_{m=1}^k\sqrt{\frac m{2m-1}}=\frac{2^{k/2}}{\binom{2k}k^{1/2}}\sim(\pi k)^{1/4}2^{-k/2}.
\]
No weights give a larger ratio: at equal weights $P_0$ and $P_2$ both take each column with probability $1/2$, so by
Remark~\ref{rem:optimal} equal weights minimise $u(\text{root})$. The order of the columns changes $q$ but not
$u(\text{root})$: in the paired order above $\ESS_q=1$, while with the order $e_1,\dots,e_k,e_1,\dots,e_k$ and with three
random orders, enumeration of all bases for $k\le12$ gives $\ESS_q$ between $0.89$ and $0.91$ at $k=12$.
\end{example}

\begin{remark}[Cost]\label{rem:cost}
The table of $\log e_r(w_j,\dots,w_n)$ for $r\le k$ costs $O(nk)$, and $u(\text{root})$ follows from \eqref{eq:root}
in $O(nk^2+k^3)$. The triangular factors of the suffix matrices
$G_j$ are computed once for all draws. A walk takes at most $n$ steps. A step needs $\det(Q^\top G_jQ)$, $\det(Q^\top G_{j+1}Q)$ and one solve, in
$O(k^3)$, and a ``take'' updates $Q$ by Lemma~\ref{lem:closed}(c); a draw costs $O(nk^3)$. The weight is computed as
$d_B$ divided by the product of the step probabilities actually used, which costs one more determinant. Since
$Q^\top G_{j+1}Q$ is a rank-one downdate of $Q^\top G_jQ$, updating one triangular factor along the walk, and the basis $Q$ by plane rotations, would lower a step to
$O(k^2)$ and a draw to $O(nk^2)$. Downdating loses accuracy when $\tau$ is close to $1$, so we refactor at every
step; a hybrid that refactors only when $1-\tau$ is small is untested. These counts are for the algorithm in real
arithmetic, not for the exact rank tests of the implementation (Section~\ref{sec:numerics}).
\end{remark}

\section{Lewis weights}\label{sec:lewis}

A zero column lies in no $k$-set with $d_B>0$ and can be deleted first, so assume $A$ has none. As $A$ has rank $k$, the matrix $M$ below is invertible for every $w\in\R^n_{>0}$. The $\ell_1$ Lewis
weights are the unique $w\in\R^n_{>0}$ with
\[
  w_i^2=a_i^\top M^{-1}a_i,\qquad M=\sum_ia_ia_i^\top/w_i
\]
\cite{Lewis1978}; the iteration $w_i\leftarrow(a_i^\top M(w)^{-1}a_i)^{1/2}$ computes them \cite{CohenPeng2015}.

\begin{theorem}\label{thm:lewis}
For the $\ell_1$ Lewis weights of $A$, $\sum_iw_i=k$ and
\[
  \sqrt{\det M}\ \le\ Z(A)\ \le\ u(\text{root})=\sqrt{e_k(w)\det M}.
\]
Consequently $Z/u(\text{root})\ge e_k(w)^{-1/2}\ge\sqrt{k!/k^k}$, and the expected number of walks of
Proposition~\ref{prop:exact} per exact sample is at most $\sqrt{k^k/k!}\approx e^{k/2}(2\pi k)^{-1/4}$.
\end{theorem}

\begin{proof}
First, $\sum_iw_i=\sum_ia_i^\top M^{-1}a_i/w_i=\operatorname{tr}(M^{-1}M)=k$. Put $v_i=M^{-1/2}a_i/w_i$. Then
$|v_i|^2=a_i^\top M^{-1}a_i/w_i^2=1$, and
$\sum_iw_iv_iv_i^\top=M^{-1/2}MM^{-1/2}=I$. Since
$A_B=M^{1/2}V_BW_B$ with $W_B=\mathrm{diag}(w_i:i\in B)$, we have $d_B=\sqrt{\det M}\,w_B|\det V_B|$, and
$|\det V_B|\le1$ by Hadamard's inequality. Hence
\begin{multline*}
  Z=\sqrt{\det M}\sum_Bw_B|\det V_B|\ \ge\ \sqrt{\det M}\sum_Bw_B\det(V_B)^2\\
   =\sqrt{\det M}\,\det\Big(\sum_iw_iv_iv_i^\top\Big)=\sqrt{\det M},
\end{multline*}
by Cauchy--Binet on the matrix with columns $\sqrt{w_i}\,v_i$. Next, $AW^{-1}A^\top=M$, so \eqref{eq:root} gives
$u(\text{root})^2=e_k(w)\det M$, and $Z\le u(\text{root})$ is Lemma~\ref{lem:nest}. Finally Maclaurin's inequality
gives $e_k(w)\le\binom nk(k/n)^k\le k^k/k!$.
\end{proof}

\begin{remark}[Sources]\label{rem:sources}
The lower bound $\sqrt{\det M}\le Z$ is the discrete case of Ball's lemma that a zonoid in isotropic position has
volume at least that of a cube \cite[Lemma~4]{Ball1991}; Lutwak, Yang and Zhang give it with its equality cases, and the
matching upper bound attained by the ball, in \cite[Theorem~2]{LutwakYangZhang2004}. The upper bound used here is not
theirs: it is the Cauchy--Schwarz quantity $u(\text{root})$, the one the samplers need. With uniform weights it is
$\sqrt{\binom nk\det(AA^\top)}$, the bound of Chakerian and Filliman \cite{ChakerianFilliman1986}, and the ratio
$Z/u(\text{root})$ then depends on $n$. The constant $\sqrt{k^k/k!}$ is the square root of Gurvits's factor for mixed
volumes \cite{Gurvits2009}, for the easier task of a zonotope with explicit generators, and the same Gram relaxation
loses the same $k!/k^k$ in Nikolov's approximation of the largest simplex \cite{Nikolov2015}.
\end{remark}

\begin{remark}[Approximate weights]
Propositions~\ref{prop:is} and~\ref{prop:exact} hold for any positive weights, and $u(\text{root})$ is computed for
the weights actually used. For arbitrary positive weights the exact-arithmetic bound $\ESS_q\ge Z/u(\text{root})$
remains valid. The simplification to $e_k(w)^{-1/2}$ and its factorial guarantee require exact Lewis weights or a
separate residual argument: for $k=1$, $A=[1\ 1]$ and $w=(0.51,0.49)$, $e_1(w)=1$ but $Z/u(\text{root})\approx0.9998$.
In the experiments below the Lewis iteration stops after at most 500 steps, so its weights are iterates.
\end{remark}

\begin{remark}[Weights that minimise the bound]\label{rem:optimal}
With $w_i=e^{x_i}$ and $\mathbf 1_B$ the indicator vector of $B$, \eqref{eq:root} gives
\[
  2\log u(\text{root})=F(x)=\log\sum_Be^{\langle x,\mathbf 1_B\rangle}+\log\sum_Bd_B^2e^{-\langle x,\mathbf 1_B\rangle}.
\]
Both terms are log-partition functions, so $F$ is convex, with $\nabla F=\mathbb E_{P_0}[\mathbf 1_B]-\mathbb
E_{P_2}[\mathbf 1_B]$ and $\nabla^2F=\operatorname{Cov}_{P_0}(\mathbf 1_B)+\operatorname{Cov}_{P_2}(\mathbf 1_B)$, for
$P_0$ and $P_2$ as in Remark~\ref{rem:hellinger}. Both marginals are computable:
$P_0(i\in B)=w_ie_{k-1}(w_{-i})/e_k(w)$, where $w_{-i}$ omits $w_i$ (all $n$ of them in $O(nk)$, from tables of $e_r$ over the prefixes and the suffixes of $w$), and $P_2(i\in B)=a_i^\top M^{-1}a_i/w_i$ with
$M=AW^{-1}A^\top$. By convexity, weights minimise $u(\text{root})$ exactly when $P_0$ and $P_2$ take each column with
the same probability; such weights maximise $Z/u(\text{root})$, the acceptance rate of Proposition~\ref{prop:exact}. Their
$u(\text{root})$ is at most that of the Lewis weights, so the bound $Z/u(\text{root})\ge\sqrt{k!/k^k}$ of
Theorem~\ref{thm:lewis} holds for it too. The Lewis weights satisfy a different condition, $P_2(i\in B)=w_i$. A column
that lies in every basis has $P_2(i\in B)=1>P_0(i\in B)$ for all weights (when $n>k$), so $F$ decreases strictly as
its weight grows and has no minimiser. The next proposition says that this is the only obstruction, and that it can be removed first.
\end{remark}

\begin{proposition}\label{prop:coloop}
Let $n>k$ and let $A$ have no zero column.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If no column lies in every basis, $F$ has a minimiser, unique up to adding a constant to $x$.
\item The column $a_i$ lies in every basis if and only if $a_i^\top(AA^\top)^{-1}a_i=1$. Then $Z(A)=|a_i|\,Z(A')$, where $A'$ is the
$(k-1)\times(n-1)$ matrix of the other columns projected onto $a_i^\perp$, in an orthonormal basis. Removing all such columns in this way leaves a
matrix that satisfies the hypotheses of \textup{(a)}.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Keeping one term of each sum,
$F(x)\ge h(x)+\log\min_{d_B>0}d_B^2$ with $h(x)=\max_{|B|=k}\langle x,\mathbf 1_B\rangle-\min_{d_B>0}\langle x,\mathbf 1_B\rangle\ge0$. If $h(x)=0$, every basis
attains the maximum over all $k$-sets, so with $v$ the $k$-th largest entry of $x$ it contains every $i$ with $x_i>v$ and no $i$ with
$x_i<v$. No column lies in every basis, and every column, being nonzero, lies in some basis, so $x$ is constant. Hence on the hyperplane
$\sum_ix_i=0$ the continuous, positively homogeneous function $h$ is at least $\delta|x|$ for some $\delta>0$, and $F$, which is unchanged when a constant is
added to $x$, attains its minimum there. If $\langle y,\nabla^2F(x)\,y\rangle=0$, then $\langle y,\mathbf 1_B\rangle$ is constant under $P_0$, which is positive on
every $k$-set, so $y$ is constant; this gives uniqueness. (b) By the matrix determinant lemma
$1-a_i^\top(AA^\top)^{-1}a_i=\det(A_{-i}A_{-i}^\top)/\det(AA^\top)$, where $A_{-i}$ omits $a_i$, and this vanishes exactly when $A_{-i}$ has rank less than $k$. For $B\ni i$,
$d_B$ is $|a_i|$ times the absolute determinant of the other columns projected onto $a_i^\perp$, and the bases of $A'$ are the sets
$B\setminus\{i\}$ with $B$ a basis of $A$. So a column of $A'$ lies in some basis, or in every basis, of $A'$ exactly when it does in $A$. In particular $A'$ has no zero column, and $n-1>k-1$. If all rows were used up, the
remaining columns would lie in no basis of $A$, which is impossible as they are nonzero.
\end{proof}

\section{A defensive mixture}\label{sec:mixture}

When every nonzero $d_B$ is equal, as for reduced incidence matrices of graphs or totally unimodular matrices, the
in-order bound tends to be loose: the factor $E$ counts every completion, including the many dependent ones, while
only bases contribute to $Z$. A loose bound need not make a weak importance sampler: in Example~\ref{ex:pairs} every
nonzero $d_B$ is $1$ and the importance sampler has effective sample size 1. On the graphs of Section~\ref{sec:experiments} both are weak. The measure
$\pi_2(B)=d_B^2/N_2$, with $N_2=\det(AA^\top)$ by Cauchy--Binet, is a projection determinantal point process and can
be sampled exactly \cite{HoughKrishnapurPeresVirag2006}. It differs from the weighted measure $P_2$ of Remark~\ref{rem:hellinger}, and it is the one to mix with here because it equals $\pi$ when every nonzero $d_B$ is equal. A defensive mixture \cite{Hesterberg1995} with it keeps a
share of both guarantees.

\begin{proposition}\label{prop:mixture}
Let $q$ be the proposal of Proposition~\ref{prop:is}, $\alpha\in(0,1)$, $q_\alpha=\alpha\pi_2+(1-\alpha)q$, and
$N_+$ the number of $B$ with $d_B>0$. Then
\[
  \ESS_{q_\alpha}\ \ge\ \max\Big((1-\alpha)\frac{Z}{u(\text{root})},\ \alpha\frac{Z^2}{N_2N_+}\Big).
\]
When every nonzero $d_B$ equals $1$, $Z=N_+=N_2$ and the bound is at least $\alpha$.
\end{proposition}

\begin{proof}
$\sum_{d_B>0}d_B^2/q_\alpha(B)$ is at most $\sum_{d_B>0}d_B^2/((1-\alpha)q(B))\le u(\text{root})Z/(1-\alpha)$ by
Proposition~\ref{prop:is}, and at most $\sum_{d_B>0}d_B^2N_2/(\alpha d_B^2)=N_2N_+/\alpha$.
\end{proof}

The weight of a draw from $\pi_2$ needs $q(B)$, which is obtained by following $B$ down the tree.

\section{Experiments}\label{sec:experiments}

\subsection{Floating point}\label{sec:numerics}
The results of Sections~\ref{sec:bound} to~\ref{sec:mixture} are statements about the algorithm in exact arithmetic.
The implementation, in Python with NumPy and SciPy and described in Appendix~\ref{app:setup}, works in floating point
and is not certified. It supplies the numerical experiments here, in Section~\ref{sec:physics}
and in the experimental appendices. Section~\ref{sec:caps} uses separate code, exact except in Section~\ref{sec:search}.
Importance weighting is unbiased given exact minors and exact draws from the recorded proposal with full support.
Floating point need not provide these: rounding can make a basis with
$d_B>0$ unreachable or break the bound $W\le u(\text{root})$, and the finite grid of a uniform random number can erase
or overrepresent a branch of very small probability. On 232 small cases ($k\le6$, $n\le12$; Gaussian, heavy-tailed, nearly parallel
and sparse) with exhaustive enumeration, counting minors below
$10^{-12}$ of the largest as zero, the proposal sums to $1$ within $1.34\times10^{-15}$, no basis with $d_B>0$ is missed, no mass falls on a zero minor, $W\le u(\text{root})$ up to rounding, and the
Lewis floor holds. On 94 small cases the product of the computed step amplitudes equals $d_B/u(\text{root})$ within a
relative $1.02\times10^{-11}$ for every basis with $d_B$ above $10^{-12}$ of the largest, and acceptance--rejection on three matrices passes $\chi^2$ tests ($p=0.11$, $0.45$, $0.30$;
200{,}000 walks each).

To find where floating point fails, 240 nearly rank-two matrices ($k\le4$, $n\le9$, a rank-two product plus
$\varepsilon$ times Gaussian noise, $\varepsilon$ from $10^{-4}$ to $10^{-13}$, with and without random column
scalings) were tested against exact rational determinants, with the screen described below switched off. Every one of the 15{,}680 bases with $d_B>0$ keeps a positive
proposal probability, up to condition numbers of $AW^{-1/2}$ near $6\times10^{14}$. The weight bound is more fragile:
it held on every matrix with $\varepsilon\ge10^{-11}$, at condition numbers up to $4\times10^{13}$, but at
$\varepsilon=10^{-12}$ and $10^{-13}$ four of the forty blocks had weights above $u(\text{root})$, the largest
$9.7\,u(\text{root})$ on a basis carrying $1.4\times10^{-5}$ of $Z$ at condition number $3\times10^{13}$. Computing $u(\text{root})$
in rational arithmetic changes these four ratios by less than 2\%, so the error is mainly in the split probabilities: the
largest departure of the logarithm of the product of the computed step amplitudes from $\log(d_B/u(\text{root}))$
grows from below $10^{-8}$ at $\varepsilon=10^{-4}$ to between $0.02$ and $4.3$ at $\varepsilon\le10^{-12}$. This is an observation on this family, not a general cutoff. The ratios depend on rounding (from $1.2$ to $19.6$
across libraries, machines and stopping steps of the Lewis iteration); all bases stayed reachable each time. The pointwise failures invalidate the proof of the floor of
Proposition~\ref{prop:is} for the computed proposal; we did not test whether the effective sample size fell below
that floor. The benchmark matrices below have condition numbers below 473, and over
their 48{,}000 importance draws the largest weight was $0.85\,u(\text{root})$.

Support also depends on branches of tiny computed split probability: the code settles each exactly, in rational
arithmetic on the stored floats. A positive branch
whose computed amplitude is not a normal floating-point number stops the run with an error, and a positive probability
below $2^{-20}$ is drawn with further uniforms, so that the $2^{-53}$ grid of a uniform cannot erase it. Every basis
whose minor, computed exactly from the stored floats, is nonzero then has positive proposal probability unless the
run stops with an error.

Reachability is not accuracy. A moderate condition number after column weighting can coexist with catastrophic
cancellation in an individual minor; a rank check can then keep a branch reachable while its probability or weight is
seriously wrong, and empirical standard errors may mislead. For $N=2^{30}$,
\[
  A=\begin{pmatrix}N&N-1&0\\3N-1&3N-4&1/N\end{pmatrix},\qquad w=(N^2,N^2,N^{-2}),
\]
the minors are $-1$, $1$ and $1-1/N$ and $AW^{-1/2}$ has condition number about $14.8$, but version~0.1.3 of the code
computed the first minor as about $384$, and 32 importance draws returned about $384$ with relative standard error
zero; in exact arithmetic they give $2$, with empirical relative effective sample size $1$, while the population value
$Z^2/\mathbb E_q[W^2]$ is about $7.81\times10^{-18}$. Version~0.1.4 estimates the relative error of each split probability to
first order, recomputes in exact rational arithmetic a split whose estimate exceeds $10^{-4}$, checks doubtful minors
exactly, and stops with an error where exact recomputation would be too large; on the example it then agrees with
exact arithmetic. Version~0.1.5 checks the root bound likewise. With unit weights on columns $(N,3N-1)$, $(N-1,3N-4)$ and their sum,
every $|$minor$|$ is $1$ and $u(\text{root})=3$, but 0.1.4 gave up to $8.2\times10^3$; no tabulated value changes. The estimate is a heuristic and can be far too large: three runs behind this note stop with this
error, two of them where the splits concerned are right to $7\times10^{-9}$ and $7\times10^{-6}$. Tables~\ref{tab:order}
and~\ref{tab:optimal}, the last row of Table~\ref{tab:xy}, the runs of Appendix~\ref{sec:optimal}, the path
condition numbers of Appendix~\ref{app:setup} and the Gaussian approximation of Section~\ref{sec:discussion} were
therefore made with this screen off. Not every alarm is false: in the random order of Table~\ref{tab:order} at
$\ell=100$, exact recomputation found split probabilities wrong by factors up to about $240$ at three of the four
points. That column measures the floating-point proposal. Unbiasedness requires the exact-draw and full-support assumptions above as well as exact minors.

Independent rational and 60-digit checks of the example and selected entries of Tables 1, 2, 3 and 5 reproduce the printed enumeration and Pfaffian digits. With independently iterated floating-point Lewis weights, both graphs' $\log u(\text{root})$ and Kirchhoff $\log Z$ agree with the code to $10^{-12}$. The reference floors are $0.0178$ and $2.94\times10^{-6}$. The plug-in floors $0.017$ and $3.1\times10^{-6}$ use geometric mean estimates of $Z$ ($-5.1\%$ and $+6.1\%$).

\subsection{Benchmark}
The instances are the families $Z_U$, $Z_N$ and $Z_{\mathrm{Exp}}$ of Chalkis, Emiris and Fisikopoulos
\cite[Table~1]{ChalkisEmirisFisikopoulos} at their sizes, on fresh random draws: directions uniform on the sphere,
lengths uniform on $[0,100]$, normal $N(50,(50/3)^2)$ or exponential with mean $30$, truncated to $[0,100]$. We add
Gaussian matrices, Gaussian matrices with column lengths multiplied by $e^{2N(0,1)}$ (``heavy columns''), and reduced
signed incidence matrices of random connected graphs with $k+1$ vertices and $n$ edges, for which $Z$ is the number
of spanning trees, known exactly by Kirchhoff's theorem. The competitor is adaptive tempered sequential Monte Carlo
\cite{DelMoralDoucetJasra2006}, started from exact draws of the measure $\pi_2$ of Section~\ref{sec:mixture}. Each method ran ten times; the
settings, and how Table~\ref{tab:bench} converts the runs into seconds for a 1\% relative error, are in
Appendix~\ref{app:setup}, which also compares the volesti package on five of the instances.

\begin{table}[ht]
\centering\small
\resizebox{\textwidth}{!}{%
\begin{tabular}{lrrrrrr}
\toprule
instance ($k\times n$) & Lewis & uniform & tempered SMC & SMC/Lewis & ESS (Lewis) & floor (Lewis)\\
\midrule
$Z_U$ $30\times60$ & 2.32 s & 7.85 s & 32.1 s & 14 & 0.97 & 0.46\\
$Z_U$ $60\times120$ & 7.14 s & 50.9 s & 179 s & 25 & 0.96 & 0.31\\
$Z_U$ $80\times160$ & 11.5 s & 101 s & 953 s & 83 & 0.96 & 0.26\\
$Z_U$ $100\times200$ & 17.6 s & 385 s & 7{,}421 s & 421 & 0.96 & 0.16\\
$Z_N$ $100\times170$ & 14.0 s & 31.0 s & 2{,}088 s & 150 & 0.96 & 0.31\\
$Z_{\mathrm{Exp}}$ $100\times150$ & 70.0 s & 412 s & 7{,}415 s & 106 & 0.87 & 0.016\\
$Z_U$ $30\times600$ & 20.8 s & 435 s & 1{,}056 s & 51 & 0.95 & 0.49\\
$Z_U$ $20\times2000$ & 58.5 s & 828 s & 1{,}263 s & 22 & 0.95 & 0.54\\
Gaussian $30\times120$ & 3.03 s & 3.85 s & 9.02 s & 3 & 0.96 & 0.52\\
heavy columns $30\times120$ & 5.23 s & 76.8 s & 20.1 s & 4 & 0.94 & 0.11\\
graph $30\times120$ & 152 s & 346 s & exact & -- & 0.37 & 0.017\\
graph $100\times200$ & 3{,}570 s & 4{,}770 s & exact & -- & 0.10 & $3\times10^{-6}$\\
\bottomrule
\end{tabular}}
\caption{Seconds to a 1\% relative error for the in-order sampler with Lewis and with uniform weights, and for
tempered SMC. ``Floor'' is a plug-in estimate of the exact-arithmetic floor $Z/u(\text{root})$ of
Proposition~\ref{prop:is}, with $Z$ estimated; the exact ratio is also the exact-arithmetic acceptance rate of
Proposition~\ref{prop:exact}. The last two columns use the ten runs: ESS is their median. On graphs $\pi_2=\pi$, so the first stage of tempered
SMC is already exact. Times use 0.1.3. Tested 0.1.4 draws took 1.2 to 1.6 times as long.}
\label{tab:bench}
\end{table}

Lewis weights are faster than uniform weights on every instance, by a factor of 1.3 to 22. The in-order sampler with
Lewis weights is faster than tempered SMC on every non-graph instance, by an extrapolated cost ratio of about 3 to 420, and the two estimates
agree within 1.05 standard errors on nine of the ten. On the heavy-column instance they differ by 2.2 standard errors;
longer runs agree ($\log Z=138.026\pm0.001$ in-order, $138.008\pm0.022$ tempered). On the two graphs the in-order
sampler is weak, with effective sample sizes 0.37 and 0.10. In a separate run (0.35 and 0.10 without mixing), the
mixture of Proposition~\ref{prop:mixture} with $\alpha=1/2$ raises them to 0.79 and 0.68, with estimates within $0.4\%$ of the exact counts, at the price of lowering
the effective sample size on $Z_U$ $60\times120$ from 0.96 to 0.54. Appendix~\ref{sec:optimal} compares the Lewis weights
with weights that reduce $u(\text{root})$ numerically (Remark~\ref{rem:optimal}).

\section{Application: stabilizer R\'enyi entropy of index one half}\label{sec:physics}

For a real fermionic Gaussian state with correlation matrix $G\in\R^{\ell\times\ell}$, Khasseh, Ramirez Trino and
Rajabpour \cite[Sec.~II]{KhassehRamirezTrinoRajabpour2026} reduce the stabilizer R\'enyi entropy of index $1/2$ to
\begin{gather*}
  M_{1/2}=2\ln\mathrm{Det}_1(G)-2\ln\mathrm{Det}_2(G),\\
  \mathrm{Det}_1(G)=\sum_{|I|=|J|}|\det G_{I,J}|,\qquad \mathrm{Det}_2(G)=\det(I+G^\top G),
\end{gather*}
the first sum over all square submatrices, the empty one included. They show that computing $\mathrm{Det}_1$ is
\#P-hard in general \cite[App.~A]{KhassehRamirezTrinoRajabpour2026}, and evaluate it where a Pfaffian formula
applies. For an interval of the infinite XY chain the Pfaffian of an explicit skew matrix $K_\ell$ is a signed sum of
all minors of $G_\ell$, and $\mathrm{Det}_1=|\Pf K_\ell|$ holds when every minor carries the sign that this expansion
assigns to it \cite[Eq.~(M2)]{KhassehRamirezTrinoRajabpour2026}. They compare the two with enumeration at small
lengths, such as $4$ and $6$ \cite[Fig.~13]{KhassehRamirezTrinoRajabpour2026}. Where some minor has the other sign,
$|\Pf K_\ell|$ is only a signed sum.

\begin{lemma}\label{lem:minors}
For $G\in\R^{\ell\times\ell}$, $\mathrm{Det}_1(G)=Z([I_\ell\mid G])$ and $\mathrm{Det}_2(G)=\det([I_\ell\mid G][I_\ell\mid G]^\top)$.
\end{lemma}

\begin{proof}
A maximal minor of $[I_\ell\mid G]$ uses a set $C$ of identity columns and a set $J$ of columns of $G$, with
$|C|+|J|=\ell$. Expanding along the identity columns gives $\pm\det G_{[\ell]\setminus C,J}$, and
$(C,J)\mapsto([\ell]\setminus C,J)$ is a bijection onto the pairs $(I,J)$ with $|I|=|J|$. The second identity is
$\det(I+GG^\top)=\det(I+G^\top G)$.
\end{proof}

So $\mathrm{Det}_1$ is a zonotope volume with $k=\ell$ and $n=2\ell$, and $\mathrm{Det}_2$ is the normaliser $N_2$ of
Section~\ref{sec:mixture}. We take $G_\ell$ for an interval of length $\ell$ of the XY chain with field $h$ and
anisotropy $\gamma$ from \cite[Eq.~(J1)]{KhassehRamirezTrinoRajabpour2026}, so that $(G_\ell)_{ab}=g_{a-b}$, and four
parameter points, two with $h>1$ and two with $h<1$.

At the two points with $h>1$ we use $|\Pf K_\ell|$ as a numerical comparison, not as an exact value. Khasseh et al.\
prove the corresponding sign condition for finite periodic chains in a region that contains both points
\cite[App.~F, Prop.~1]{KhassehRamirezTrinoRajabpour2026}, and leave it open for intervals of arbitrary length
\cite[Sec.~VI.A]{KhassehRamirezTrinoRajabpour2026}; we have not checked that it passes to the interval. At these two
points $\ln|\Pf K_\ell|$ agrees with exhaustive enumeration of $\ln\mathrm{Det}_1$ for every $\ell$ from $2$ to $12$,
within $3\times10^{-13}$, as it should if every minor at these lengths has the reference sign.
At the two points with $h<1$ the condition fails already for a $1\times1$ minor. An exact expansion for
$\ell\le4$ shows that $\Pf K_\ell$ counts the entry $(a,b)$ of $G_\ell$ with the sign of the diagonal entries times
$(-1)^{a+b+[a>b]}$, so it needs $g_{-1}$ and $g_0$ of opposite signs. At the points with $h>1$, $g_0>0$ and $g_{-1}$ is $-0.16566$ and $-0.25658$, but at $(0.5,0.5)$ and
$(0.3,0.9)$, $g_0>0$ and $g_{-1}\approx0.12370$ and $0.01420$. There $|\Pf K_\ell|$ falls below $\mathrm{Det}_1$ for
every $\ell$ from $2$ to $12$. We make no claim about other points with $h<1$.

\begin{table}[ht]
\centering\small
\resizebox{\textwidth}{!}{%
\begin{tabular}{rlrrrrrr}
\toprule
$\ell$ & $(h,\gamma)$ & $\ln|\Pf K_\ell|$ & reference $\ln\mathrm{Det}_1$ & in-order $\ln\mathrm{Det}_1$ & ESS & $M_{1/2}$ & $\ln r_0$\\
\midrule
10 & $(1.5,0.5)$ & 7.8412 & 7.8412 (enum.) & $7.8305\pm0.0047$ & 0.92 & $1.888\pm0.009$ & $-3.3$\\
10 & $(1.2,0.8)$ & 8.4038 & 8.4038 (enum.) & $8.3929\pm0.0045$ & 0.92 & $3.346\pm0.009$ & $-2.0$\\
10 & $(0.5,0.5)$ & 6.9074 & 7.6920 (enum.) & $7.6950\pm0.0043$ & 0.93 & $2.951\pm0.009$ & $-3.0$\\
10 & $(0.3,0.9)$ & 6.8755 & 6.9477 (enum.) & $6.9443\pm0.0047$ & 0.92 & $1.412\pm0.009$ & $-4.5$\\
12 & $(1.5,0.5)$ & 9.4434 & 9.4434 (enum.) & $9.4459\pm0.0054$ & 0.89 & $2.346\pm0.011$ & $-4.2$\\
12 & $(1.2,0.8)$ & 10.1602 & 10.1602 (enum.) & $10.1572\pm0.0053$ & 0.90 & $4.103\pm0.011$ & $-2.6$\\
12 & $(0.5,0.5)$ & 8.4134 & 9.3810 (enum.) & $9.3839\pm0.0051$ & 0.90 & $3.556\pm0.010$ & $-3.7$\\
12 & $(0.3,0.9)$ & 8.3878 & 8.4765 (enum.) & $8.4778\pm0.0054$ & 0.90 & $1.707\pm0.011$ & $-5.5$\\
40 & $(1.5,0.5)$ & 31.875 & $31.910\pm0.031$ & $31.884\pm0.016$ & 0.67 & $8.41\pm0.03$ & $-16.9$\\
40 & $(0.5,0.5)$ & 29.494 & $33.038\pm0.031$ & $33.030\pm0.016$ & 0.66 & $12.03\pm0.03$ & $-14.0$\\
40 & $(0.3,0.9)$ & 29.559 & $29.881\pm0.012$ & $29.867\pm0.012$ & 0.79 & $5.67\pm0.02$ & $-20.3$\\
100 & $(1.5,0.5)$ & 79.942 & $79.867\pm0.034$ & $79.943\pm0.027$ & 0.40 & $21.35\pm0.05$ & $-45.1$\\
100 & $(0.5,0.5)$ & 74.668 & $83.701\pm0.040$ & $83.716\pm0.034$ & 0.30 & $30.23\pm0.07$ & $-36.9$\\
100 & $(0.3,0.9)$ & 74.927 & $75.705\pm0.086$ & $75.730\pm0.020$ & 0.56 & $14.22\pm0.04$ & $-52.9$\\
\bottomrule
\end{tabular}}
\caption{The XY interval. Reference values are exhaustive enumeration at $\ell=10$ and $12$ and tempered SMC (four runs of
1{,}000 particles) at $\ell=40$ and $100$. In-order: 4{,}000 draws at $\ell=10$ and $12$, 2{,}000 at $\ell=40$ and $100$,
with Lewis weights; $\pm$ is one standard error, and $M_{1/2}$ uses the in-order value. $\ln r_0$ uses the enumerated
$\mathrm{Det}_1$ at $\ell=10$ and $12$ and the in-order estimate at $\ell=40$ and $100$. The Pfaffian column is a
numerical comparison. The last row was computed without the screen of Section~\ref{sec:numerics}.}
\label{tab:xy}
\end{table}

Table~\ref{tab:xy} gives the results. At $\ell=10$ and $12$ all eight enumerated values are matched: six within
$0.73$ standard errors, and the two at $\ell=10$ with $h>1$ low by $2.30$ and $2.43$, on one shared random stream. At
$(h,\gamma)=(1.5,0.5)$ and $\ell=100$ the in-order estimate is within one standard error of the Pfaffian
($79.943\pm0.027$ against $79.942$), and tempered SMC is low by $2.2$ of its standard errors. At
$(h,\gamma)=(0.5,0.5)$ the estimated absolute-minor sum exceeds the Pfaffian magnitude by a factor of about $e^{9}$, so a value of $M_{1/2}$ from
the Pfaffian would be off by about $18$.

\begin{table}[ht]
\centering\small
\begin{tabular}{rlrrrrrr}
\toprule
$\ell$ & $(h,\gamma)$ & $I$ first & $G$ first & random & paired & $\ln\mathrm{Det}_1$, paired & $\ln|\Pf K_\ell|$\\
\midrule
40 & $(1.5,0.5)$ & 0.69 & 0.76 & 0.63 & 0.94 & $31.873\pm0.004$ & 31.875\\
40 & $(1.2,0.8)$ & 0.60 & 0.67 & 0.56 & 0.89 & $34.755\pm0.006$ & 34.760\\
40 & $(0.5,0.5)$ & 0.65 & 0.64 & 0.61 & 0.82 & $33.015\pm0.007$ & 29.494\\
40 & $(0.3,0.9)$ & 0.78 & 0.76 & 0.69 & 0.80 & $29.886\pm0.008$ & 29.559\\
100 & $(1.5,0.5)$ & 0.39 & 0.51 & 0.32 & 0.82 & $79.937\pm0.008$ & 79.942\\
100 & $(1.2,0.8)$ & 0.23 & 0.35 & 0.22 & 0.67 & $87.473\pm0.011$ & 87.477\\
100 & $(0.5,0.5)$ & 0.31 & 0.32 & 0.30 & 0.53 & $83.718\pm0.015$ & 74.668\\
100 & $(0.3,0.9)$ & 0.50 & 0.55 & 0.49 & 0.53 & $75.738\pm0.015$ & 74.927\\
\bottomrule
\end{tabular}
\caption{Effective sample size on the XY interval in four column orders, with Lewis weights, pooled over 4{,}000 draws: the $\ell$ identity columns
first, as in Table~\ref{tab:xy}; the columns $Ge_i$ of $G$ first; one random order; and the paired order $e_1,Ge_1,e_2,Ge_2,\dots$. The Pfaffian is a comparison value: it matches enumeration at
the two points with $h>1$ for $\ell\le12$ and falls below $\mathrm{Det}_1$ at the two points with $h<1$. The runs are separate from those of Table~\ref{tab:xy}, whose effective sample sizes differ from the first column by up to $0.06$. Computed without the screen of Section~\ref{sec:numerics}, which discusses the random order at $\ell=100$.}
\label{tab:order}
\end{table}

Table~\ref{tab:xy} decides all identity columns before any column of $G$. The entries of $G$ decay away from its diagonal, so the
$i$-th columns of $I$ and $G$ are strongly coupled, as the equal columns of Example~\ref{ex:pairs} are. At $\ell=12$ the paired order gives 0.96 to 0.99 at the four points, against 0.88 to 0.91 for the other three orders. Table~\ref{tab:order} compares four orders, which leave
$u(\text{root})$ unchanged. Deciding $e_i$ and $Ge_i$ one after the other gives the largest effective sample size at every point except $(0.3,0.9)$ at
$\ell=100$. At $\ell=100$ it raises the value from 0.23--0.39 to 0.53--0.82 at three points, which divides the number of draws for a given precision by 2.6 to 7, and
leaves it near 0.5 at $(0.3,0.9)$. With the weights of Appendix~\ref{sec:optimal} in place of the Lewis weights, every effective sample size changes by less than
0.05. So at three of the four points much of the loss in Table~\ref{tab:xy} comes from the column order.

The bound is weak at these sizes. At $\ell=100$ the plug-in estimate of the floor $Z/u(\text{root})$ is only
$e^{-18}$ to $e^{-26}$
(and the Lewis bound $\sqrt{k!/k^k}$ is $e^{-48}$), so Proposition~\ref{prop:is} says nothing useful there; the
evidence for these values is the measured effective sample size, 0.30 to 0.56, and agreement with the Pfaffian at the two
points with $h>1$ and with tempered SMC at the other two. At $\ell=40$ it is $e^{-6.7}$ to $e^{-9.8}$. In cost, 2{,}000
in-order draws at $\ell=100$ take about 46\,s, and at equal precision the in-order sampler is 3.8, 4.4 and 43 times
faster than tempered SMC at the three points; at $\ell=40$ the factors are 2.6, 2.1 and 0.7, so there tempered SMC
is faster at $(0.3,0.9)$.

The last column of Table~\ref{tab:xy} compares the $|\text{amplitude}|^2$ sampler of Collura, De Nardis, Alba and Lami
\cite{ColluraDeNardisAlbaLami2026}. It draws $(I,J)$ with probability $\det(G_{I,J})^2/\mathrm{Det}_2$, which by
Lemma~\ref{lem:minors} is $\pi_2$ for $[I\mid G]$. Reweighting its draws for index $1/2$ gives relative effective
sample size $\mathrm{Det}_1^2/(\mathrm{Det}_2N_+)$, the second term of Proposition~\ref{prop:mixture} without the factor
$\alpha$; when every
minor is nonzero this is $r_0=\mathrm{Det}_1^2/(\mathrm{Det}_2\binom{2\ell}{\ell})$, and otherwise $r_0$ is a lower
bound. At $\ell=100$, $r_0$ is $e^{-37}$ to $e^{-53}$. That paper does not evaluate index $1/2$. Rajabpour
\cite[\S S6.3]{Rajabpour2026} estimates differences of such sums on open chains of length up to 120 with a Markov-chain bridge,
in a nearly sign-coherent deformation; the in-order sampler gives absolute values without a mixing time, though at
these sizes, as noted, without a useful a priori bound.

\FloatBarrier
\section{Removing impossible completions by rank}\label{sec:caps}

A dependent completion contributes nothing to $D$ but still contributes its whole weight to $E$.
This happens even at the root, long before the walk reaches a decision that would force the determinant
to vanish. For example, in Example~\ref{ex:pairs} impose a limit of one take per pair. Only the $2^k$
bases survive in $E$ at the root. With unit weights both sums are then $2^k$ and every attempt succeeds.
Can the gain still be exponential when no two columns are parallel and the column matroid is connected?

\subsection{Changing one of the two measures}
Assume $A$ has full row rank, with no zero columns. Fix a collection $\mathcal L$ of subsets of the
labels before the walk. Write $h(B)=1$ if
\[
 |B\cap F|\le \operatorname{rank} A_F\quad\text{for every }F\in\mathcal L
\]
and $h(B)=0$ otherwise. Each basis passes this test. At a node $(j,S)$ of Section~\ref{sec:bound}, put
\begin{equation}\label{eq:caps}
 E_{\mathcal L}(j,S)=\sum_T h(S\cup T)w_T,\qquad
 U_{\mathcal L}(j,S)=\sqrt{E_{\mathcal L}(j,S)D(j,S)} .
\end{equation}
The sum runs over the same completions as before. In Remark~\ref{rem:hellinger} this amounts to
conditioning $P_0$ on passing the test, with $P_2$ unchanged.

\begin{proposition}[Acceptance gain]\label{prop:caps}
Use $U_{\mathcal L}$ in the rejection walk of Proposition~\ref{prop:exact}. In exact arithmetic
the accepted law remains $d_B/Z$. For the same positive weights the acceptance probabilities satisfy
\begin{equation}\label{eq:gain}
 \frac{a_{\mathcal L}(w)}{a_\emptyset(w)}
 =\sqrt{\frac{e_k(w)}{E_{\mathcal L}(1,\emptyset)}}
 =\frac{1}{\sqrt{P_0(h=1)}}.
\end{equation}
The gain is strict exactly when some $F\in\mathcal L$ has
$\operatorname{rank} A_F<\min(k,|F|)$. Both probabilities are invariant under reordering the labels.
\end{proposition}
\begin{proof}
Use $+$ and $-$ for the two children. The factors contributed by taking $j$ differ in the two sums,
\[
 E_{\mathcal L}=w_j E_{\mathcal L,+}+E_{\mathcal L,-},\qquad
 D=D_+/w_j+D_-.
\]
Cauchy--Schwarz on the componentwise square roots gives
$U_{\mathcal L,+}+U_{\mathcal L,-}\le U_{\mathcal L}$. If a basis extends the prefix,
both sums are positive. Otherwise $D=0$, including a suffix too short, a dependent prefix or a
cap already exceeded. At a leaf $E_{\mathcal L}=h(S)$ and $D=d_S^2$, so $U_{\mathcal L}=d_S$
even at an excluded leaf. The walk divides only at positive nodes. Its probability of reaching $B$
telescopes to $d_B/U_{\mathcal L}(1,\emptyset)$.
Summing and comparing the two root bounds gives \eqref{eq:gain}. Every $k$-set has positive product
weight, and the largest intersection it can have with $F$ is $\min(k,|F|)$.
\end{proof}

Nesting alone would allow us to discard a basis. Any fixed indicator gives the same split
identities, but a discarded basis has leaf bound zero. If any basis remains, the resulting law is
proportional to $h(B)d_B$. Reducing even one rank cap by one loses a basis, since an independent
set spanning $A_F$ extends to a basis of $A$.

For comparison, append an all-ones column to the duplicated coordinates of
Example~\ref{ex:pairs}. With the pair caps, $2^k$ bases omit this column and
$k2^{k-1}$ include it, omitting one coordinate. All retained determinants have
magnitude one, so unit weights still give acceptance one. The extra column connects
the pairs, but parallel copies can be merged and then relabelled by a fair coin.
Theorem~\ref{thm:planes} removes this parallelism as well.

\begin{example}[A lower effective sample size]\label{ex:cap-ess}
Take $e_1,e_1,e_2,e_2$ in this order, with unit weights, and cap only the first pair at one.
The acceptance probability rises from $2/\sqrt6$ to $2/\sqrt5$. The two child bounds at the root become
$2$ and $\sqrt6$, because after skipping the first label the second pair still contributes to the
product sum. The importance sampler takes the first label with probability
$2/(2+\sqrt6)<1/2$, while the target includes it with probability $1/2$. Thus the importance
weight is no longer constant and $\ESS_q$ falls strictly from one.
\end{example}

A family is \emph{laminar} if any two members are disjoint or one contains the other. Laminarity
enters only in computing $E_{\mathcal L}$. The allowed subsets form a laminar matroid
\cite{FifeOxley2017}. The tree computation in Appendix~\ref{app:caps} is a weighted
special case of recursive cardinality inference \cite[\S\S4--5]{TarlowEtAl2012}.
It leaves the squared-determinant sum unrestricted. It requires neither its evaluation under
general constraints nor a search for a good family of caps.

\subsection{An exponential separation without parallel columns}
For this construction let $m$ count coordinate planes, so $k=2m$. Use the $3m+1$ labels
\begin{equation}\label{eq:planes}
 C_i=(e_i,f_i,e_i+f_i)\quad(1\le i\le m),\qquad
 g=\sum_{i=1}^m(e_i+2f_i),
\end{equation}
where the pairs $(e_i,f_i)$ form the standard basis of $\mathbb R^{2m}$. Impose the $m$ disjoint
caps $|B\cap C_i|\le2$. The column $g$ links the planes.

\begin{theorem}[Rank caps versus all positive weights]\label{thm:planes}
For $m\ge2$ the column matroid of \eqref{eq:planes} is simple and connected. The capped walk
with unit weights and the best unrestricted acceptance satisfy
\begin{align}
 a_{\mathcal L}(\mathbf 1)^2
   &=\frac89+\frac{1}{9(m+1)(2m+1)},\label{eq:capped-rate}\\
 \sup_{w>0}a_\emptyset(w)
   &\sim \frac23(4\pi/3)^{1/4}m^{3/4}(2/3)^m
       \qquad(m\to\infty).\label{eq:best-original}
\end{align}
The supremum permits different weights on every label at each $m$. Both conclusions hold
in every column order.
\end{theorem}

\begin{proof}
There are no zero or parallel columns. Each triple is a circuit, as is the set consisting of $g$
and the coordinate basis, since every coordinate of $g$ is nonzero. These circuits link all
labels, excluding a nontrivial direct sum.

Without $g$, a retained set takes a pair in every plane. Each pair has absolute determinant one.
With $g$, exactly one plane supplies a singleton. Eliminate the components of $g$ in the other
planes using their pairs. The remaining absolute determinant is $|\det(x,e_i+2f_i)|$, namely
$2,1,1$ for $x=e_i,f_i,e_i+f_i$. Thus the retained sets are exactly the bases.
With $b=3^m$, the two strata give the following sums for unit weights.
\begin{center}
\begin{tabular}{@{}lrrr@{}}
\toprule
Choice & Bases & $\sum d_B$ & $\sum d_B^2$\\
\midrule
Without $g$ & $b$ & $b$ & $b$\\
With $g$ & $mb$ & $4mb/3$ & $2mb$\\
\bottomrule
\end{tabular}
\end{center}
Hence $Z=(1+4m/3)b$ and the capped bound is $b\sqrt{(1+m)(1+2m)}$,
giving \eqref{eq:capped-rate}.

For $s=0,1$ put $N_s=\binom{3m}{2m-s}$. These count all sets in the two strata.
Write $E_s,D_s$ for their contributions to the \emph{unrestricted} root sums and let $G_s$
be the geometric mean of $w_B$ over all sets in stratum $s$. The arithmetic--geometric mean
inequality gives $E_s\ge N_sG_s$. To bound $D_s$ the key is that the mean of $\log w_B$ depends
only on individual inclusion probabilities. In stratum zero the uniform law on bases and
the uniform law on all sets include each triple label with probability $2/3$. Therefore
$D_0\ge b/G_0$. In stratum one the same comparison on the support gives $D_1\ge mb/G_1$
using $d_B\ge1$. This already gives exponential decay. To recover the constant we account for
the minors of magnitude two.

Set $t=(2m+2)/(2m-1)$ and let $J(B)$ count the labels of type $e_i$ in $B$.
On bases containing $g$ give $B$ probability proportional to $d_B^2 t^{-J(B)}$.
A full pair contributes $1+2/t$ in total and a singleton $2+4/t$, giving normalizer
$C=2m(1+2/t)^m$. In either type of plane the probability of selecting $e_i$ is
$2/(t+2)=(2m-1)/(3m)$. All the other triple labels are symmetric under this law.
By the fixed size their marginals must also equal $(2m-1)/(3m)$. These are the uniform-set
marginals in stratum one. Consequently $\mathbb E\log w_B=\log G_1$ and
$\mathbb E J=(2m-1)/3$. Jensen's inequality now gives
\[
 D_1=C\,\mathbb E[t^{J(B)}/w_B]
 \ \ge\ C\,t^{(2m-1)/3}/G_1
 \ \ge\ 2mb\,t^{-1/3}/G_1 ,
\]
where $t+2\ge3t^{1/3}$ gives the last step. Combining the strata yields
\[
 u(\mathrm{root})\ge\sqrt{E_0D_0}+\sqrt{E_1D_1}
 \ge\sqrt{N_0 b}+t^{-1/6}\sqrt{2mN_1 b}.
\]
For the reverse comparison give $g$ weight $y=\sqrt{m+1}$ and the remaining labels weight one.
Since $N_1/N_0=2m/(m+1)$, the squared root bound is
\[
 (N_0+yN_1)b(1+2m/y)=\big(\sqrt{N_0b}+\sqrt{2mN_1 b}\big)^2 .
\]
Thus with $T_m=Z/(\sqrt{N_0b}+\sqrt{2mN_1 b})$,
\begin{equation}\label{eq:sandwich}
 T_m\le\sup_{w>0}a_\emptyset(w)\le t^{1/6}T_m.
\end{equation}
As $t\to1$, Stirling's formula $N_0\sim\sqrt{3/(4\pi m)}(27/4)^m$ gives
\eqref{eq:best-original}.
\end{proof}

\begin{figure}[tb]
\centering
\includegraphics[width=\linewidth]{rank_caps/acceptance.pdf}
\caption{Acceptance per attempt on \eqref{eq:planes}. The capped rate uses unit weights.
The upper bound applies to every unrestricted weighting. The explicit choice $w_g=\sqrt{m+1}$
attains the lower end of \eqref{eq:sandwich}. Lines join integer values of $m$.}
\label{fig:rank-caps}
\end{figure}

\subsection{What the comparison measures}\label{sec:competitors}
Figure~\ref{fig:rank-caps} compares the bounds as the number of planes grows.
At $m=2,3,4$ the counts of absolute determinants $(0,1,2)$ are
$(8,21,6)$, $(102,81,27)$ and $(882,297,108)$ respectively.
At $m=2$ reducing the first cap to one loses 18 bases and retains determinant sum 12 of 33.
The resulting walk still satisfies nesting.

Theorem~\ref{thm:planes} compares two bounds for a particular rejection sampler.
The displayed structure also permits a simpler direct draw. Give the no-$g$ case weight three
and each choice of deficient plane weight four. Draw one of the $3+4m$ tickets uniformly,
choose each full pair uniformly and independently, and, for a deficient plane, include $g$
and choose its singleton in proportions $2:1:1$. Each basis then has probability
$3d_B/((3+4m)3^m)=d_B/Z$. This takes $O(m)$ elementary choices with no rejection of a
whole sample.

Without identifying planes one can use the unit-weight $D$ splits of Lemma~\ref{lem:closed}
to draw by $d_B^2$. Since $d_B\in\{1,2\}$ on bases, keeping with probability $1/d_B$
works and accepts with probability $(1+4m/3)/(1+2m)>2/3$.

\subsection{Finding the sets for a given matrix}\label{sec:search}
The columns \eqref{eq:planes} show which sets to cap. In general they have to be found,
and it helps to bound the intersections from below as well. Write $F^c=[n]\setminus F$. Since
$|B\cap F|=k-|B\cap F^c|$, every basis satisfies
\begin{equation}\label{eq:two-sided}
 k-\operatorname{rank}A_{F^c}\ \le\ |B\cap F|\ \le\ \operatorname{rank}A_F .
\end{equation}
The left inequality is the cap on $F^c$, so Proposition~\ref{prop:caps} applies when $\mathcal L$ contains
both $F$ and $F^c$. A laminar family together with its complements need not be laminar. The tree
computation still works, because a lower bound only deletes the low-degree coefficients at a node
(Appendix~\ref{app:caps}).

Take a binary tree whose leaves are the columns and impose \eqref{eq:two-sided} at every node.
We start from the better of two trees. One uses the positions of the nonzero entries. The other also uses ranks
and inclusion probabilities under the unrestricted product law. Each of 10{,}000 random
moves cuts off a subtree and attaches it elsewhere. A move is kept if the product sum at the root
does not grow, with the weights held at the best unrestricted ones. Then we minimise the restricted root
bound over the weights. This is again convex in $\log w$, since
$\log E_{\mathcal L}$ is still a logarithm of a sum of exponentials.

\begin{table}[tb]
\centering\small
\resizebox{\textwidth}{!}{%
\begin{tabular}{llrrrrrr}
\toprule
& & \multicolumn{2}{c}{acceptance} & \multicolumn{2}{c}{gain} & \multicolumn{2}{c}{effective sample size}\\
matrix & size & no bounds & both & caps only & both & no bounds & both\\
\midrule
Graph & $30\times120$ & $0.018$ & $0.040$ & $1.6$ & $2.2$ & $0.379\pm0.010$ & $0.400\pm0.009$\\
Graph & $100\times200$ & $1.3\times10^{-5}$ & $2.4\times10^{-3}$ & $2.9$ & $183$ & $0.170\pm0.012$ & $0.183\pm0.017$\\
Graph, second & $100\times200$ & $9.7\times10^{-6}$ & $1.7\times10^{-3}$ & $2.9$ & $174$ & $0.126\pm0.016$ & $0.219\pm0.011$\\
Graph, third & $100\times200$ & $1.8\times10^{-5}$ & $3.2\times10^{-3}$ & $2.9$ & $182$ & $0.170\pm0.016$ & $0.216\pm0.021$\\
Graph & $100\times400$ & $6.9\times10^{-7}$ & $1.8\times10^{-5}$ & $2.0$ & $27$ & $0.009\pm0.009$ & $0.019\pm0.014$\\
Two entries & $30\times60$ & $0.026$ & $0.11$ & $2.5$ & $4.3$ & $0.561\pm0.009$ & $0.640\pm0.006$\\
Two entries & $100\times200$ & $9.5\times10^{-7}$ & $6.0\times10^{-5}$ & $2.1$ & $63$ & $0.154\pm0.022$ & $0.188\pm0.012$\\
Three entries & $30\times60$ & $0.16$ & $0.22$ & $1.2$ & $1.4$ & $0.799\pm0.004$ & $0.829\pm0.003$\\
Three entries & $100\times200$ & $8.5\times10^{-4}$ & $2.5\times10^{-3}$ & $1.4$ & $3.0$ & $0.397\pm0.015$ & $0.470\pm0.011$\\
\bottomrule
\end{tabular}}
\caption{Rank bounds found by search. ``Caps only'' repeats the search with the upper bounds alone, for the same number
of moves. Every bound uses its own numerically optimised weights. For the graphs $Z$ is the exact number of
spanning trees. For each other matrix both rates use the same estimate of $Z$ from the walk with both bounds, with estimated
relative standard error at most $0.04$. The gains do not depend on $Z$. The effective sample sizes come from 4{,}000 draws,
in the column order of the tree found with both bounds, with bootstrap standard errors.}
\label{tab:search}
\end{table}

Table~\ref{tab:search} gives one search per matrix and constraint mode. The first two graphs are those of Table~\ref{tab:bench}, and the second
and third graphs of size $100\times200$ use new seeds of the same generator. The other matrices have two or three standard normal entries per
column, in random rows. On the three graphs of size $100\times200$ the gain is $174$ to $183$ with both
bounds, against $2.9$ with the caps alone. At these rates an exact sample takes a few hundred attempts on average, where the
unrestricted walk needs more than 50{,}000. With two entries per column the gain is $4.3$ and $63$, and with three it is
$1.4$ and $3.0$. The estimated effective sample size is higher with the bounds on every matrix, by more than
two standard errors on four of the nine, although Example~\ref{ex:cap-ess} shows that it can fall. At
$100\times400$ the 4{,}000 draws do not resolve either value.

The rows for graphs and for two entries per column only test the bounds, since both kinds of matrix have direct exact
samplers. For graphs $d_B=d_B^2$, so the target is determinantal \cite{HoughKrishnapurPeresVirag2006}. If every column has at most two
nonzero entries, let each row $r$ choose a column $j$ with probability proportional to $|A_{rj}|$ and point to the
other row of that column, or to itself if there is none. Suppose the pointers close a cycle on rows $R$ with chosen columns $J$.
Always keep a cycle of one row. For a longer cycle let $f$ be the product of the chosen $|A_{rj}|$, and $b$ the product when
each column is assigned to its other row. Keep it with probability $|\det A_{R,J}|/(f+b)$ if its columns are distinct
and never otherwise. This is at most one, because $|\det A_{R,J}|$ is $f+b$ or $|f-b|$. If the cycle is not kept, its rows choose again.
A basis with a nonzero minor assigns a column to every row so that each component has a cycle with positive keeping probability. From
any partial walk, choices that follow this assignment either erase a rejected cycle containing an older choice, or reach a kept cycle or a finished row.
So a bounded number of such choices and successful keeping trials finishes the walk, with probability bounded away from zero for the
given matrix, and the process stops with probability one.
This is cycle popping, proved by Kassel and Kenyon for symmetric edge weights on a
graph \cite[Theorem~1]{KasselKenyon2017}. The argument only uses independent choices at the rows, so it also covers
weights that depend on the direction, parallel columns and columns with one entry. The final choices have probability proportional to
the product of the absolute values of their entries and the keeping probabilities. Summing over the two directions of each longer cycle
gives $|\det A_B|$. Guo and Jerrum use the same method to count bases of bicircular matroids approximately \cite{GuoJerrum2021}.
On the $100\times200$ matrix with two entries per column a draw used about $155$ column choices on average.

We know of no such direct sampler for three entries per column, where the gains are small.
The gain also falls as the columns fill up. If every $k$ columns are independent, then \eqref{eq:two-sided} holds for every $k$-set
and the bounds remove nothing. The search is local, with no guarantee on its gain.

\section{Discussion}\label{sec:discussion}

The guarantee of Theorem~\ref{thm:lewis} is exponential in $k$, while on the random zonotope families of Table~\ref{tab:bench}
other than graphs the measured effective sample size stays near $0.9$ up to $k=100$ and plug-in estimates of the floor stay
above $0.01$. Remark~\ref{rem:hellinger} says where the gap lives: the floor is the mean of $e^{-L}$ over paths and the
effective sample size depends on its spread, and Example~\ref{ex:pairs} shows that the two can differ by a factor
exponential in $k$. The rank constraints in Section~\ref{sec:caps} can raise the floor, but
a general bound on that spread remains open. A Gaussian
approximation of $L$ under $q$ would give $\ESS_q\approx e^{-\operatorname{Var}(L)}$; using the Lewis iterates and pooling 2,000 draws per instance, the empirical
approximation agrees with pooled ESS to within $0.02$ on the non-graph instances. This is empirical, since high ESS
alone does not control the variance of $L$. On the graphs it is far below the pooled ESS ($0.23$ against $0.37$, $0.034$ against $0.090$). On the free-fermion
matrices, where the floor collapses, the measured effective sample size also falls. The arguments of Sections~\ref{sec:bound} and~\ref{sec:samplers} apply to any two probability measures on $k$-sets
whose sums over the completions of each node can be computed, provided the support of one contains the support of the
other (here $P_0$ is positive on every $k$-set): every subtree with positive mass under both then contains a leaf of
positive mass under both, and the two samplers target the normalised geometric mean with the same guarantees in terms
of the affinity. The closed forms of Lemma~\ref{lem:closed} are specific to determinants. Without the support
condition the walk can enter a subtree whose children all have zero bound. The numerical behaviour is also a limit.
On the stress family every enumerated positive basis had a finite proposal log probability, up to condition numbers
near $6\times10^{14}$, but the pointwise weight bound failed in some cases above $10^{12}$.

For a fixed collection of rank constraints the gain in \eqref{eq:gain} depends only on
how much product mass it excludes. The search of Section~\ref{sec:search} found useful collections on
sparse matrices, but the gain was at most about $3$ on those for which we know no direct exact sampler. The comparisons in Sections~\ref{sec:experiments}
and~\ref{sec:physics} all use the original product sum.

The order of the columns remains a choice. It does not change the acceptance rate or the floor $Z/u(\text{root})$
(Remark~\ref{rem:hellinger}), but it does change the effective sample size: between 1 and about 0.9 in
Example~\ref{ex:pairs}, and by up to a factor of about 3 on the XY matrices of length 100 (Table~\ref{tab:order}); on
the benchmark instances its effect is not examined. In both cases deciding strongly coupled columns one after the
other gave the largest effective sample size, except at $(h,\gamma)=(0.3,0.9)$ at $\ell=100$. We have no rule for
choosing a good order in general.

\appendix

\section{Implementation and experimental setup}\label{app:setup}

\subsection*{Implementation}
The implementation is in Python with NumPy and SciPy. It keeps each $G_j$ as a triangular square root $R_j$ with
$R_j^\top R_j=G_j$, computed backward: $R_j$ is the triangular factor of $a_j^\top/\sqrt{w_j}$ stacked over $R_{j+1}$, so no Gram
matrix is formed. At a step, QR factorizations of $R_jQ$ and $R_{j+1}Q$ give the two determinants of
Lemma~\ref{lem:closed}(b) as squared products of diagonal entries, and $\tau$ comes from one triangular solve. Both
$\tau$ and $1-\tau$ are computed directly, not by subtraction, and so are $p$ and $1-p$; when the remaining columns are
exactly the $m$ still needed, $p=\tau=1$. The relevant condition numbers are those of the projected weighted suffix matrices, with columns
$Q^\top a_i/\sqrt{w_i}$ for $i\ge j$; a solve against $Q^\top G_jQ$ would square them. Section~\ref{sec:numerics} reports the condition
number of $AW^{-1/2}$. On the benchmark instances of Table~\ref{tab:bench} with Lewis weights, along 50 sampled paths per instance, the condition numbers of the
projected matrices themselves, at the nodes with more than $m$ columns left, were at most $250$.

\subsection*{Benchmark settings}
The competitor is adaptive tempered sequential Monte Carlo \cite{DelMoralDoucetJasra2006}. It starts from exact draws
of $\pi_2$, with normaliser $\det(AA^\top)$, and lowers the exponent from $2$ to $1$ in steps chosen to keep the
effective sample size of the incremental weights at $0.5$; each step resamples and makes $k$ down--up moves at the new
exponent. The intermediate measures $d_B^p$, $1\le p\le2$, have Lorentzian generating polynomials
\cite{BrandenHuh2020,AnariLiuOveisGharanVinzant2019}, so these moves mix rapidly. The competitor's code is vectorised
across particles; the in-order loop is not.

Each method ran ten times, with 200 draws per run for the in-order sampler and 500 particles per run for tempered
SMC, one process per instance on one thread. Table~\ref{tab:bench} gives the seconds needed for a 1\% relative error. For the
in-order sampler the 2{,}000 weights of an instance are independent, and the figure is $(1/\hat\ESS-1)\times(\text{seconds per draw})/10^{-4}$ with $\hat\ESS$ the
effective sample size pooled over all of them; its bootstrap standard error is 3 to 5\% with Lewis weights, 18\% on the larger graph, and 3 to 24\% with uniform weights. For tempered SMC, whose
particles are dependent within a run, it is $\operatorname{sd}(\log\hat Z)^2\times(\text{seconds per run})/10^{-4}$, uncertain by about $\pm50\%$ with ten runs. The Lewis weights took at most $0.05$\,s per instance and are not included.

\subsection*{Comparison with volesti}
\begin{table}[ht]
\centering\small
\resizebox{\textwidth}{!}{%
\begin{tabular}{lrrrr}
\toprule
instance & runs & seconds per run & mean $\log Z$ (sd), volesti & $\log Z$, in-order (Lewis)\\
\midrule
$Z_U$ $30\times60$ & 5 & 25 & 139.181 (0.111) & $139.166\pm0.003$\\
$Z_U$ $60\times120$ & 5 & 351 & 280.253 (0.068) & $280.357\pm0.005$\\
$Z_U$ $30\times600$ & 1 & 612 & 218.794 & $218.784\pm0.002$\\
$Z_U$ $100\times200$ & 1 & 2{,}930 & 458.726 & $458.530\pm0.004$\\
$Z_{\mathrm{Exp}}$ $100\times150$ & 1 & 2{,}713 & 325.336 & $325.334\pm0.006$\\
\bottomrule
\end{tabular}}
\caption{The volesti package (version 1.1.2-10, default settings, error parameter $0.1$, one core), whose zonotope
$\sum_i[-a_i,a_i]$ has volume $2^kZ$; the column gives $\log Z$.}
\label{tab:volesti}
\end{table}

Table~\ref{tab:volesti} compares the C++ package volesti \cite{ChalkisFisikopoulos2021}, at its default settings, on
the same matrices. Its run times match those published for these sizes (337\,s and 2{,}652\,s for $Z_U$
$60\times120$ and $100\times200$ in \cite[Table~4]{ChalkisEmirisFisikopoulos}). Its estimates agree with the in-order
sampler to within 1.6\% on three instances, are 10\% low on average on $Z_U$ $60\times120$ (within its stated error
target), and one run is 22\% high on $Z_U$ $100\times200$. At its measured spread on the two smallest instances,
volesti would need about $3{,}200$\,s and $16{,}000$\,s for a 1\% relative error, against about 2.3\,s and 7.1\,s for the
in-order sampler, in a different language. Five instances at default settings support no general conclusion about
volesti.

\section{Weights that reduce the bound: experiments}\label{sec:optimal}

Starting from the Lewis weights, L-BFGS on $F$ of Remark~\ref{rem:optimal} brought the largest difference of the two
column marginals below $3\times10^{-7}$ in 7 to 133 iterations and at most 2\,s per instance. Table~\ref{tab:optimal}
compares the resulting weights with the Lewis weights on the instances and seeds of Table~\ref{tab:bench}. They raise
the plug-in estimate of the exact-arithmetic acceptance rate most, among the non-graph instances, where the Lewis
floor is lowest: from 0.016 to 0.51 on $Z_{\mathrm{Exp}}$ and from 0.11 to 0.59 on the heavy-column instance. The effective sample
size of importance sampling changes by less than $0.01$, except on $Z_{\mathrm{Exp}}$ (0.867 to 0.959), the
heavy-column instance (0.942 to 0.960) and the larger graph (0.096 to 0.142). The larger graph has six columns in
every basis, and their final weights were each more than $e^{30}$ times every weight of the other columns; there
Remark~\ref{rem:optimal} rules out a finite minimiser. With these columns removed by Proposition~\ref{prop:coloop}(b), which leaves a $94\times194$ matrix,
L-BFGS stops after 13 iterations at weights within a factor of 4.1 of each other, and the sampler is still weak: the plug-in floor is
$1.4\times10^{-5}$ and the effective sample size $0.12$, pooled over 2{,}000 draws.

Measured in this way, the gain is larger for exact sampling than for importance sampling. In exact arithmetic the expected number of walks of Proposition~\ref{prop:exact} per
exact sample is $u(\text{root})/Z$. With the L-BFGS weights its plug-in estimate is 1.7 to 2.2 on the non-graph instances, including the
three with $k=100$, against 1.8 to 61 with Lewis weights.

\begin{table}[ht]
\centering\small
\resizebox{\textwidth}{!}{%
\begin{tabular}{lrrrr}
\toprule
instance ($k\times n$) & floor (Lewis) & floor (L-BFGS) & ESS (Lewis) & ESS (L-BFGS)\\
\midrule
$Z_U$ $30\times60$ & 0.46 & 0.59 & 0.966 & 0.968\\
$Z_U$ $60\times120$ & 0.31 & 0.50 & 0.964 & 0.966\\
$Z_U$ $80\times160$ & 0.26 & 0.46 & 0.960 & 0.964\\
$Z_U$ $100\times200$ & 0.16 & 0.45 & 0.956 & 0.961\\
$Z_N$ $100\times170$ & 0.31 & 0.45 & 0.959 & 0.962\\
$Z_{\mathrm{Exp}}$ $100\times150$ & 0.016 & 0.51 & 0.867 & 0.959\\
$Z_U$ $30\times600$ & 0.49 & 0.50 & 0.945 & 0.946\\
$Z_U$ $20\times2000$ & 0.54 & 0.54 & 0.947 & 0.947\\
Gaussian $30\times120$ & 0.52 & 0.52 & 0.964 & 0.964\\
heavy columns $30\times120$ & 0.11 & 0.59 & 0.942 & 0.960\\
graph $30\times120$ & 0.017 & 0.018 & 0.368 & 0.375\\
graph $100\times200$ & $3.1\times10^{-6}$ & $1.4\times10^{-5}$ & 0.096 & 0.142\\
\bottomrule
\end{tabular}}
\caption{Lewis iterates against L-BFGS iterates that reduce $u(\text{root})$ (Remark~\ref{rem:optimal}), with the seeds of
Table~\ref{tab:bench}. ``Floor'' is the plug-in estimate of $Z/u(\text{root})$, with $Z$ estimated by the same runs;
the ESS is the median over ten runs of 200 draws. The larger graph has no minimiser, so its L-BFGS row
depends on where the iteration stopped. Computed without the screen of Section~\ref{sec:numerics}.}
\label{tab:optimal}
\end{table}

\FloatBarrier
\section{Exact computation with laminar caps}\label{app:caps}

Here is one implementation of \eqref{eq:caps}. The tree gives the restricted product sum.
A bordered determinant gives the other sum without computing an orthonormal basis.

\subsection{Residual ranks}
Remove empty and repeated sets. Add the ground set and every singleton, which have ranks
$k$ and one. Order the sets by inclusion, with each set joined to its smallest strict superset.
The children partition each nonsingleton. There are at most $2n-1$ nodes, since each
internal node has at least two children. To construct the tree in increasing order of set size,
keep for each label its current maximal block. The distinct blocks meeting the next set must
have total size equal to that set's size. Otherwise one of them crosses it. Compute the rank
of each set once by elimination.

At a prefix $(j,S)$ write $r=k-|S|$ and $b_F=\operatorname{rank} A_F-|S\cap F|$.
If some $b_F<0$, return zero for the product sum. Give singleton $i$ polynomial
$1+w_i z$ if undecided and $1$ otherwise. At a nonsingleton multiply the child polynomials.
At every node, including singletons, truncate to degree $\min(b_F,r)$.
The coefficient of $z^d$ counts the weights of allowed $d$-element selections from the
undecided part of $F$ satisfying all caps below and including $F$ together with $S$.
Indeed each selection splits uniquely across the children and later multiplication can
only increase its degree. The coefficient of $z^r$ at the root is $E_{\mathcal L}(j,S)$.

The lower bounds in \eqref{eq:two-sided} fit the same tree. For each node compute
$\operatorname{rank}A_{F^c}$ as well, and delete the coefficients of degree below
$k-\operatorname{rank}A_{F^c}-|S\cap F|$ at $F$. The splitting argument is unchanged. The extra ranks take
$O(n^2k^2)$ field operations before the walk. The cost of an attempt does not change.

\subsection{A rational determinant}
For $H=A_S$ and $s=|S|$ the suffix matrix $G_j$ in Lemma~\ref{lem:closed} gives
\begin{equation}\label{eq:border}
 D(j,S)=(-1)^s\det\begin{pmatrix}G_j&H\\H^\top&0\end{pmatrix}.
\end{equation}
Replace the lower right block by $-I_s/t$ for $t>0$. The determinant becomes
$(-1/t)^s\det(G_j+tHH^\top)$. By Cauchy--Binet the latter determinant has degree at
most $s$ in $t$. The coefficient of $t^s$ takes all columns of $H$ and is precisely
$D(j,S)$. Let $t\to\infty$. This also covers singular $G_j$ and dependent selected columns.

\subsection{Operation counts}
Let $M$ be the total size of the completed family, at most $n(2n-1)$. Beyond reading and
deduplicating the input, the tree needs $O(n\log n+M)$ set and label operations with standard
hash tables. Ranks take $O(k^2 M)$ field operations and suffix sums $O(nk^2)$.
The stored sets and suffix matrices take $O(M+nk^2)$ words.

Even with ordinary dense convolution, a tree query takes $O(nk)$ field operations.
View successive products at each node as binary merges of disjoint blocks of sizes $a,b$.
For $a,b\ge1$ each costs $O(\min(a,k)\min(b,k))$. Put $F(x)=x^2$ up to $k$ and
$F(x)=2kx-k^2$ thereafter. Then
\[
 F(a+b)-F(a)-F(b)\ge\min(a,k)\min(b,k).
\]
If both sizes are at most $k$, the difference is $2ab-(a+b-k)_+^2$, and
$(a+b-k)_+\le\min(a,b)$. If $a\ge k$, the difference is $2kb-F(b)$.
Summing telescopes to at most $2kn$. Initial products with 1 add $O(nk)$.
The determinant has order at most $2k$. Recomputing both child sums for at most $n$
decisions thus takes $O(n^2k+nk^3)$ field operations per attempt after preprocessing.
Independent restarts multiply this upper bound by $1/a_{\mathcal L}$ in expectation.

\subsection{Sampling from the squared ratios}
For rational data let $x,y$ be the squares of the two child-to-node ratios.
Partition $[0,1)$ at $\sqrt x$ and $1-\sqrt y$ into take, reject and skip intervals.
Generate an independent uniform binary fraction one fair bit at a time. Stop when its
whole dyadic interval is contained in one part, testing endpoints or their complements
by rational squaring. Boundary events have probability zero. After $d$ bits at most two
cells can remain unresolved. Summing the tail bound $\min(1,2^{1-d})$ from $d=0$
gives at most three expected bits per decision. There is no fixed worst-case bit cap.

For total binary input length $L$, a common denominator of the tree coefficients is
the product of the weight denominators. There are at most $2^n$ summands of scaled
size at most $2^L$. For the border one may use the product of the squared matrix-entry
denominators times the product of the weight numerators. Cleared entries have
$O(L+\log n)$ bits. Expanding minors gives $B=O(k(L+\log(nk+1)))$ bits including
denominators. In elimination with pivoting, the remaining entries are ratios of
bordered pivot minors by the Schur complement and the running pivot product is a
signed minor. This also bounds reduced fractions in the rank computations.
Schoolbook arithmetic with Euclidean reduction costs at most $O(B^3)$ bit operations
per field operation. The branch comparisons use $O(B+d)$-bit quantities and the tail
bound above preserves a polynomial expected bit cost per attempt. No such uniform
conclusion about the number of attempts follows for general matrices.

\section*{Software and data}
The original implementation, the experimental scripts and their outputs are archived under
the Apache-2.0 licence, with a script that reruns the checks, in version~0.1.5 at
\href{https://doi.org/10.5281/zenodo.25182581}{doi:10.5281/zenodo.25182581}. They use Python~3.14 with NumPy~2.4
and SciPy~1.16 (BSD-3-Clause licences). The comparison in Table~\ref{tab:volesti} uses the R package volesti
1.1.2-10 (LGPL-3) under R~4.6.

The separate \texttt{rank\_caps} supplement includes the rational walk,
the generator for Figure~\ref{fig:rank-caps} and three exact checks. They compare both
sums against enumeration in 9,094 prefix and weight cases, test 479 deterministic bit
sequences, and check the tilted marginals for $m=2,3,4$. The tests include deliberately
invalid caps.

The \texttt{rank\_search} supplement holds the floating-point search, its trees and the measurements in
Table~\ref{tab:search}. Its check covers 309 small matrices by enumeration and recomputes the gains from the stored trees.
It also includes the cycle-popping sampler and tests it on 40 small matrices by enumeration.
It uses NumPy and SciPy. Ranks are numerical except for the graphs.
Neither supplement is in version~0.1.5. Both are in the ZIP file attached to this paper's record,
\href{https://doi.org/10.5281/zenodo.25182613}{doi:10.5281/zenodo.25182613}, with the source of the paper and a copy of version~0.1.5.

\section*{A note on process}\label{process}
Learned Response Labs is a research collaboration between the author and AI systems.
The proofs, text, software and other artifacts of this program were primarily generated by
AI coding harnesses (OpenAI Codex and Anthropic Claude Code) operating adversarially:
results were reviewed in multi-model audits, each system checking work produced by the other.
The author designed and directed the research program.

The experiments cover only the instances tested, and the paper makes no priority claim.
The decision to circulate it is the author's; the mathematics awaits external verification.
Accordingly the results are offered as \emph{proof candidates pending external review}, and no claim
in this paper should be treated as established until that review has occurred.

\smallskip
\noindent\copyright\ 2026 Adam Guetz. Text and figures are licensed under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0} and original software under
\href{https://www.apache.org/licenses/LICENSE-2.0}{Apache 2.0}.

\bibliographystyle{amsplain}
\bibliography{references}

\end{document}